\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in,top=1.01in,bottom=1.00in,headheight=14pt,headsep=17pt,footskip=29pt]{geometry}
\usepackage{fancyhdr,xcolor}
\usepackage[unicode,colorlinks=true]{hyperref}
\definecolor{ink}{HTML}{164F64}
\hypersetup{linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Sharp identifiability thresholds for paired measurements with unknown gains},
 pdfauthor={Ryan Werner Bastek}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathcal E}
\newcommand{\V}{\mathcal V}
\newcommand{\I}{\mathcal I}

\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Sharp identifiability thresholds for paired\\[3pt] measurements with unknown gains\par}
\vspace{10pt}
{\large Ryan Werner Bastek\par}
\vspace{2pt}
{\small \href{https://orcid.org/0009-0006-1988-7715}{ORCID 0009-0006-1988-7715}\par}
\vspace{4pt}
January 3, 2027
\end{center}
\begin{abstract}
A paired record compares an unknown coefficient row $D_i$ at each observed site with its shift $D_i-\mu e$, where the row $e$ and the nonzero scalar $\mu$ are known. Each record has one unknown gain ratio shared across its sites. For $p\ge2$ sites, $q\ge3$ coefficients per row and $n$ complete records, generic uniqueness holds exactly when $n(p-1)>pq$, assuming $D_i$ and $e$ are independent. At equality, generic data have $n!/((n-q)!)^p-2$ distinct complex fits. For any positive tolerance, a nonempty real open set admits all these fits simultaneously with real rows within that tolerance of the true rows and positive gain ratios within that tolerance of one. For incomplete observations we give a graph criterion distinguishing local from global uniqueness. We apply the results to values and derivatives through order two for two shifted wave equations. In four dimensions, 31 generic paired records at two sites determine the coefficient rows when the common sources are unrestricted and unknown. At a site known to be source-free, eight generic paired records determine its row in four dimensions.
\end{abstract}

\section{Introduction}
Suppose an experiment records two fields at several sites. Each field is known up to its own multiplicative constant. At a given site, applying one linear functional to the first field and a known shift of that functional to the second would give the same value if the fields were calibrated. How many records determine the functionals?

This problem arises for a differential operator $D$ when the two experiments solve
\[
             D u_r=h_r,\qquad (D-\mu) v_r=h_r
\]
for a known constant $\mu\ne0$ and an unknown source $h_r$. The field values and their derivatives give two columns of numbers at each site. The coefficients of $D$ form a row acting on either column. Eliminating the source leaves one equation per observed site and record, with one unknown scale ratio per record.

A parameter count suggests that $n$ records at $p$ sites should determine $pq$ coefficients when $n(p-1)=pq$. At this count even an invertible Jacobian gives an incomplete answer. For example, for two sites and three coefficients per site, six records generically give eighteen complex fits. A seventh record generically leaves just one.
\subsection{The model and the complete case}

Fix a nonzero real row $e$ of length $q$, a real $\mu\ne0$, and true rows $D_i$ with $D_i,e$ linearly independent for each $i$. Let $G$ be a simple bipartite graph with sites $i\in\{1,\ldots,p\}$, records $r\in\{1,\ldots,n\}$ and edge set $\E$. Assume $p\ge2$, $n\ge1$, $q\ge3$ and no isolated records. At edge $ir$ we observe two columns in $\R^q$. With the physical scales restored, these columns satisfy
\begin{equation}\label{compat}
             D_i A_{ir}=(D_i-\mu e)B_{ir}=:h_{ir}.
\end{equation}
For each $r$, the entire list of $A$ columns is known up to one nonzero scalar, and the list of $B$ columns up to another. A \emph{fit} consists of rows $F_i$ and finite nonzero ratios $\lambda_r$ such that
\begin{equation}\label{fit}
       F_i A_{ir}=\lambda_r(F_i-\mu e)B_{ir}\qquad (ir\in\E).
\end{equation}
Replacing the lists by $a_r A$ and $b_r B$ multiplies $\lambda_r$ by $a_r/b_r$ and preserves every fitted row. We can therefore use \eqref{compat} for analysis. The true fit is $(D,\mathbf1)$. Statements about positive ratios use positive changes of scale.

For fixed $D$, the compatible data form a product $\V_D$ of $|\E|$ linear spaces of dimension $2q-1$, one for each edge. \emph{Generic} means outside a proper algebraic subset of this space, using its complexification for complex statements. Equivalent polynomial exclusions can be imposed over the reals by taking real and imaginary parts. Real open sets are relative to $\V_D$ in the Euclidean topology. In particular, any nonempty real open set meets every generic set. We can generically require $h_{ir}\ne0$ on all edges, in which case the true rows force the true ratios.

\begin{theorem}[Complete observations]\label{main}
Let $G$ be complete and put $\delta=n(p-1)-pq$.
\begin{enumerate}
\item If $\delta>0$, generically the true fit is the only complex fit.
\item If $\delta<0$, generically the real fits near the truth form a smooth manifold of dimension $-\delta$. Any one prescribed row coordinate can vary locally.
\item If $\delta=0$, generically there are exactly
\begin{equation}\label{count}
                        \frac{n!}{((n-q)!)^p}-2
\end{equation}
distinct complex fits, all simple. For generic real data at least two are real. There is no generic uniqueness even with positive ratios.
\end{enumerate}
More precisely, at equality, for every $\eta>0$ there is a nonempty real open set of compatible data on which every fit in \eqref{count} is real and satisfies
\[
     \|F_i-D_i\|<\eta,\qquad \lambda_r>0,\qquad |\lambda_r-1|<\eta
     \quad\text{for every }i,r .
\]
\end{theorem}

The threshold for generic uniqueness is consequently
\[
                   n_*=\left\lfloor\frac{pq}{p-1}\right\rfloor+1.
\]
The open set can depend on $\eta$. The last assertion gives no frequency for positive fits under random sampling. Section~\ref{graph} gives a graph test for uniqueness. Section~\ref{degree} counts solutions at equality and proves the positivity assertion. Section~\ref{waves} treats wave equations. Section~\ref{checks} includes integer data for which all eighteen fits in the six-record example have positive ratios.

\subsection{Related work}
Li, Lee and Bresler \cite[Theorem 2.1 in the preprint]{li} obtain a sharp sample bound in blind gain and phase calibration for a common sensing matrix and an unknown diagonal factor. Here the columns vary with both indices and the known shift fixes the scale of each coefficient row. The distinction between a finite generic fiber and generic injectivity occurs more broadly in algebraic inverse problems \cite{breiding}.

For two sites there is a direct connection to algebraic vision. Homogenize a row as $[F:t]$. For each observation consider the rational map
\[
           [F:t]\longmapsto [F A_{ir}:(F-\mu t e)B_{ir}]\in\PP^1 .
\]
Away from the centers of these maps, equality of the images for the two sites is the unified critical locus of Bertolini, Notari and Turrini \cite[Definition 2.4 in the preprint]{bnt}. The expected dimension for unrestricted maps is $2q-n$. Our maps have three prescribed correspondences, two of which have inadmissible gains. We must account for these correspondences and for reality of solutions.

For rank-$r$ matrices with $r+1$ observed entries per column, Pimentel-Alarc\'on, Boston and Nowak \cite[Theorems 1--2 in the corrected preprint]{pbn} characterize generic finite completion and give a sufficient condition for generic unique completion. Whiteley's scene-analysis matroid \cite[Theorem 4.1]{whiteley} tests independence by counts on incidence subsets. Here the allowed Jacobian entries at the truth vary independently. Matching decides local uniqueness, and a boundary condition on tight sets decides global uniqueness.

The unrestricted count is a multihomogeneous B\'ezout number \cite[Section 3.2]{jer}. Related counts occur in single-beam interference alignment \cite[Theorem 4 in the preprint]{gbs}. For dynamic networks, Wang, Hendrickx and Dimarogonas \cite[Theorem 3]{wang} bound the generic number of fits by a product of binomial coefficients in a square case.

McKelvey and McLennan \cite{mm} construct games attaining their bound on regular totally mixed Nash equilibria. Every pure strategy has positive probability at each counted equilibrium. More generally, McLennan \cite{mcl} attains the full count for unrestricted multihomogeneous systems with all roots real and in a prescribed nonempty open set. Here every equation must also vanish at three prescribed points. A common projective change can place all roots close together without changing any cross-ratio. To control the ratios in Section~\ref{pins}, we bring two roots together while keeping every other root separated from this pair in each record coordinate.

For the differential application, Bal and Uhlmann \cite[Section 3]{bal} recover elliptic coefficients up to gauge from internal solutions. Lassas, Liimatainen and Salo \cite[Proposition A.5 in the preprint]{lls} prescribe compatible harmonic jets by boundary control. Tao \cite{tao} studies a conformal scale from a massive response with unknown endpoint gains. Our data are finite lists of derivatives for two settings. We allow freely varying unknown interior sources, which makes exact realization of those lists possible.
\section{Which missing observations matter?}\label{graph}

For a site set $S$, let $d(S)$ count all edges incident to $S$, and let $\I(S)$ consist of records whose neighbors all belong to $S$. Define
\[
  f(S)=d(S)-q|S|-|\I(S)|,\qquad
  b_i(S)=\#\{r\notin\I(S):ir\in\E\}\quad(i\in S).
\]
Call $S$ \emph{tight} if $f(S)=0$. For nonzero true readings, a change confined to $S$ leaves the gains of records outside $\I(S)$ fixed, since each has an unchanged neighbor. Thus $f(S)$ counts the excess of equations over free parameters for such a change. The $b_i(S)$ edges at a site $i$ with fixed gain give linear equations for that row.

\clearpage
\begin{theorem}[Observation graph]\label{sparse}
The true fit is generically locally unique if and only if
\begin{equation}\label{hall}
                       f(S)\ge0\quad\text{for every site set }S.
\end{equation}
Generic global uniqueness holds if and only if \eqref{hall} holds and
\begin{equation}\label{peel}
      \text{every nonempty tight }S\text{ contains some }i\text{ with }b_i(S)\ge q .
\end{equation}
When both tests hold, the generic conclusion excludes all other complex fits. If either test fails, a nonempty real open set admits a second real fit with positive ratios, even if the rows are restricted to arbitrarily small open neighborhoods of the true rows.
\end{theorem}

\subsection{Local uniqueness and variable counts}

At the truth, differentiating the residual of \eqref{fit} with respect to the parameters gives
\begin{equation}\label{jac}
               \dot F_i C_{ir}-h_{ir}\dot\lambda_r,
               \qquad C_{ir}=A_{ir}-B_{ir}.
\end{equation}
Every $C_{ir}$ and $h_{ir}$ can be chosen independently. Indeed, solve
\[
        e B_{ir}=-D_i C_{ir}/\mu,\qquad (D_i-\mu e)B_{ir}=h_{ir}
\]
and set $A_{ir}=B_{ir}+C_{ir}$. The two rows on the left are independent. Thus the allowed entries in the Jacobian are independent coordinates. A matching of columns to distinct incident equations gives a generically nonzero minor, as the corresponding determinant monomial cannot cancel.

Consider any set of parameter columns involving sites $T$ and ratios indexed by $R$. It has at most $q|T|+|R|$ columns. The number of adjacent equations is
\[
       d(T)+\sum_{r\in R}|N(r)\setminus T|,
\]
where $N(r)$ is the neighborhood of $r$. The excess of adjacent equations over columns is at least $f(T)$, since only $r\in\I(T)$ can contribute a deficit. Under \eqref{hall}, Hall's theorem \cite{hall} therefore matches every column. Full column rank gives local uniqueness by the inverse function theorem applied to a square subsystem.

Suppose instead that $S$ is inclusion-minimal with $f(S)=-k<0$. Vary only the rows at $S$ and the ratios at $\I(S)$, freezing all other parameters at their true values. The active system has $d(S)$ equations and $d(S)+k$ variables. Delete any one site coordinate column. For a subset of the remaining columns with site support $T\subsetneq S$, the preceding excess is nonnegative by minimality. When $T=S$ the excess is at least $1-k$, since one site column is missing. Add $k-1$ auxiliary equations adjacent to every remaining column. Hall's theorem gives a perfect matching. Removing the auxiliary equations shows that the actual Jacobian still has full row rank after the deletion.

The implicit function theorem now gives a local $k$-dimensional family in which the deleted coordinate can be prescribed freely near its true value. Equations outside $S$ are unchanged, and all ratios stay positive for sufficiently small variations. This proves the local criterion, including failure of local uniqueness when \eqref{hall} fails.

\subsection{Excluding other fits}

Suppose \eqref{hall} and \eqref{peel} hold. Work over $\C$ and take all $h_{ir}\ne0$. If a different fit exists, let $S$ be the exact set of changed rows. This set is nonempty. For each $r\notin\I(S)$ an unchanged site forces $\lambda_r=1$. At any $i\in S$ the $b_i(S)$ corresponding equations then read
\[
                       (F_i-D_i)C_{ir}=0.
\]
If $b_i(S)\ge q$ these columns generically span, by the freedom in \eqref{jac}. This excludes every nonempty tight set.

For $f(S)>0$ fix the competing parameters. Each edge at $S$ imposes one extra independent linear constraint on its compatible pair. Indeed, dependence would require
\[
             F_i=cD_i,\qquad \lambda_r(F_i-\mu e)=c(D_i-\mu e).
\]
If $c=0$, the second equality contradicts $\lambda_r\mu e\ne0$. Comparing coefficients of $D_i$ now gives $\lambda_r=1$, and comparing coefficients of $e$ gives $c=1$, contrary to $i\in S$. Different edges have separate data coordinates. The space of data and competing parameters therefore has dimension at most
\[
   \dim\V_D-d(S)+q|S|+|\I(S)|=\dim\V_D-f(S)<\dim\V_D .
\]
For clarity, on each of finitely many charts one may eliminate a data coordinate per incident edge using a nonzero pivot. The resulting rational parametrization uses fewer variables than the dimension of the data space, so its coordinates are algebraically dependent. Taking the finite union over pivots and site sets proves generic uniqueness.

\subsection{A second real fit at a tight set}

Assume \eqref{hall} and let $S$ be a nonempty tight set with $b_i(S)<q$ at every $i\in S$. Choose $F_i$ as close to $D_i$ as desired, with $D_i,F_i,e$ linearly independent. This is possible for $q\ge3$. Leave the other rows unchanged. Set $\lambda_r=2$ on $\I(S)$ and $\lambda_r=1$ elsewhere. We construct data giving both fits and make the alternative persist under perturbation.

Suppress the edge indices and write $C=A-\lambda B$. On an edge at $S$ with $\lambda=2$, choose $C$ freely. Solve the three independent equations
\begin{equation}\label{construct}
 eB=-\frac{FC}{2\mu},\qquad FB=1-\tfrac12 FC,\qquad
 DB=-DC+\tfrac12 FC,\qquad A=C+2B.
\end{equation}
Then $DA=(D-\mu e)B=(F-D)C$ and $FA=2(F-\mu e)B=2$. On an edge at $S$ with $\lambda=1$, choose $C$ in $\ker(F-D)$ and solve $eB=-DC/\mu$. Set $A=C+B$. Both fits hold, and $B$ can be chosen so that both readings are nonzero. Take arbitrary compatible data elsewhere.

At the alternative, the derivative of the active equations on the active parameters is
\begin{equation}\label{altjac}
 \dot F_i C_{ir}-\dot\lambda_r\quad(r\in\I(S)),\qquad
 \dot F_i C_{ir}\quad(r\notin\I(S)).
\end{equation}
This square matrix can be made invertible. The matching argument for \eqref{hall} applies to the active columns alone. Tightness gives a perfect matching. Each site is matched to $q$ equations, including all its $b_i(S)$ boundary equations. Choose their $C$ columns linearly independent in the $(q-1)$-dimensional kernel and complete them to a basis on the other site-matched edges. Put $C=0$ on the edges matched to ratios. Ordering these last equations first gives a triangular block matrix with invertible diagonal blocks.

Perturb the freely chosen internal columns slightly to keep the derivative invertible and make $(F-D)C\ne0$ on every internal edge. The choices in \eqref{construct} vary continuously using a fixed right inverse. The implicit function theorem at the alternative now preserves a distinct fit with positive ratios through a real open set of compatible data. All inactive equations hold at the frozen parameters. This completes the proof of Theorem~\ref{sparse}. \hfill$\square$
\subsection{Testing the graph}

The subset conditions admit a test with one maximum matching. The alternating search is the reachability step of the Dulmage--Mendelsohn decomposition \cite{dm} on the expanded graph. The subsequent site removals test \eqref{peel}. Make a bipartite graph with the parameter columns on one side and the equations on the other, joining the allowed positions in \eqref{jac}. If the matching misses a column, \eqref{hall} fails by the preceding argument. Otherwise start at all unmatched equations, move from each reached equation to all adjacent columns, and from each reached column to its matched equation.

Let $X$ be the unreached columns. Their adjacent equations are precisely their matched equations. Indeed, each neighbor must be unreached, hence matched, and its matched column must also be unreached. Thus $|N(X)|=|X|$. The site support $U$ of $X$ has $0\ge f(U)\ge0$. Conversely, a tight $S$ supplies as many columns (at $S$ and $\I(S)$) as adjacent equations. All those equations must be matched to those columns. No search path from an unmatched equation can enter this set. Thus $U$ contains every tight site set.

For tight $U$ one has $f(U\setminus\{i\})=q-b_i(U)$. Remove a site with $b_i(U)=q$ while possible, preserving tightness. Any tight subset violating \eqref{peel} survives each removal, since $b_i$ can only increase on passing to a smaller set containing $i$. The process ends with the empty set exactly when \eqref{peel} holds.

\begin{example}[One observation changes global uniqueness]\label{design}
Use four sites and $4q+1$ records, each at exactly two sites. The table gives the number assigned to each pair. The other two pairs are unused.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Design & $\{3,4\}$ & $\{1,2\}$ & $\{1,3\}$ & $\{2,3\}$\\
\midrule
I  & $2q+1$ & $2$ & $q$ & $q-2$\\
II & $2q+1$ & $2$ & $q-1$ & $q-1$\\
\bottomrule
\end{tabular}
\end{center}
In either design, $d(S)-|\I(S)|$ counts the records meeting $S$. Any set meeting $\{3,4\}$ has positive excess. It meets $2q+1$ records there, plus at least $q$ others if it includes one of sites 1 and 2, or $2q$ others if it includes both. On $\{1,2\}$ both designs are tight. In design I, site 1 has $q$ boundary observations. The only other nonempty tight set is $\{2\}$, which also has $q$ boundary observations. In design II, both sites have only $q-1$ boundary observations and neither singleton is tight. Both designs have generic local uniqueness. Only design I has generic global uniqueness.
\end{example}

\paragraph{Complete observations.}
For every nonempty proper $S$ we have $f(S)=(n-q)|S|$. On the full set, $f=\delta$ and every boundary count is zero. Thus the graph criterion proves the strict upper bound and the positive-ratio ambiguity at equality in Theorem~\ref{main}. If $\delta<0$, the full Jacobian has generic full row rank. To see this, apply the auxiliary-equation matching argument to all columns, using $-\delta$ auxiliary equations, since $f(T)\ge\delta$ for every $T$. After deleting any one site column, $-\delta-1$ auxiliary equations suffice, since every proper nonempty $T$ has $f(T)>\delta$. The implicit function theorem gives the dimension and coordinate variation asserted in Theorem~\ref{main}.
\clearpage
\section{Counting the fits at equality}\label{degree}

Assume throughout this section that the observations are complete and
\[
             pn=pq+n,\qquad m=n-q=n/p,\qquad M=\frac{n!}{(m!)^p}.
\]
The unrestricted count and its attainment over $\R$ are special cases of McLennan \cite{mcl}. We give the construction and prove the separation properties needed to prescribe three zeros.

\subsection{An unrestricted system}

Write
\[
  X=(\PP^q)^p\times(\PP^1)^n,\qquad
  x=(X_1,\ldots,X_p,Y_1,\ldots,Y_n)
\]
over $\C$. For each edge $ir$, let $L_{ir}$ be an arbitrary bilinear form in the homogeneous coordinates of $X_i$ and $Y_r$. Denote the affine space of coefficient arrays by $\mathcal L$. A zero is \emph{simple} if the derivative in local coordinates on $X$ is invertible. Here $\dim X=pn$.

\begin{lemma}\label{unrestricted}
A generic array has $M$ simple zeros and no others. All $M$ are real on a nonempty real open set. Generically, the following also hold.
\begin{enumerate}
\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
\item Distinct zeros differ in every site and record coordinate.
\item At each site, any three distinct zeros have noncollinear site coordinates.
\item At every zero and edge, the functional $Y\mapsto L_{ir}(X_i,Y)$ is nonzero.
\end{enumerate}
\end{lemma}

\begin{proof}
To count the zeros, take $L_{ir}=\ell_{ir}(X_i)k_{ir}(Y_r)$, with real linear factors in general position at each vertex. At most $q$ site factors can vanish at a given site and at most one record factor at a record. Since these capacities sum to $pn$, exactly one factor vanishes on each edge and every capacity is attained. Assign each record to the site at which its record factor vanishes. Each site gets $m=n-q$ records. There are $M$ assignments, each giving a unique real zero. These zeros are simple because the selected linear factors have independent differentials within each factor of $X$ and all complementary factors are nonzero.

The arrays with a nonsimple zero form a Zariski closed set. Indeed, the incidence of a zero with deficient derivative is closed by the rank condition, and projection along the projective variety $X$ is closed. On the complement, each fiber is finite because it is compact and discrete. Its cardinality is locally constant by the implicit function theorem and compactness. This complement is connected over $\C$ since a line through two of its points meets the exceptional set in only finitely many points. The count is therefore $M$ throughout. At a real array with all zeros simple and real, the nearby continuations of the zeros stay real for real perturbations, by conjugation and local uniqueness.

For the first property, consider two ordered distinct zeros that agree at exactly $a$ sites and $b$ records. Their parameter space has dimension $2pn-qa-b$. At each edge their two evaluations impose independent conditions on its coefficients unless both coordinates agree, since rank-one evaluation tensors are proportional only in that case. Thus the incidence has dimension at most
\[
  \dim\mathcal L -qa-b+ab.
\]
For $0<a+b<p+n$ the deficit is positive since
\[
 qa+b-ab=a(n-b)(1-1/p)+b(1-a/p)>0.
\]
Taking the finite union over choices of equal coordinates excludes these pairs generically.

For a triple of distinct zeros satisfying the first property, the three evaluations at any edge are independent. Indeed, a linear combination of two rank-one tensors with both coefficients nonzero has rank two when the two left factors and the two right factors are each independent. Hence the conditions impose $3pn$ independent linear equations over a configuration space of dimension $3pn$. Collinearity at a site is a proper algebraic condition on that space for $q\ge2$. It lowers the dimension of the incidence below $\dim\mathcal L$. Finally, for a single zero, requiring $L_{ir}(X_i,\cdot)=0$ at a given edge imposes two linear equations there in place of one. This extra condition again lowers the dimension. In each case the Zariski closure of the projection has dimension at most that of the incidence.
\end{proof}

\subsection{Making all gain ratios positive}\label{sec:fold}

The product construction gives many real zeros, but an arbitrary choice of three of them need not give positive ratios after normalization. We will choose two zeros that nearly coincide in \emph{every} record coordinate, while every other zero remains separated from both in those coordinates. The resulting cross-ratios will all be close to one.

The argument uses a simple double zero of the unrestricted system. For related results on a generic multiple root of sparse polynomial systems see Esterov \cite[Corollary 3.23 in the preprint]{esterov}. We give the argument in our projective setting because we need a real degeneration and separation in each individual record coordinate.

\begin{lemma}[A real collision]\label{collision}
There is a sequence of real arrays satisfying all the conclusions of Lemma~\ref{unrestricted}, with all $M$ zeros real, for which two zeros converge to a single point $x_*$. The remaining $M-2$ zeros have distinct limits, each differing from $x_*$ in every record coordinate.
\end{lemma}

\begin{proof}
Write $N=\dim\mathcal L$ and work first over $\C$. Consider the projection
\[
 \pi: Z=\{(L,x)\in\mathcal L\times X:L_{ir}(X_i,Y_r)=0
       \text{ for all }i,r\}\longrightarrow\mathcal L .
\]
The source is a vector bundle over $X$, smooth and irreducible of dimension $N$. The projection is proper and generically finite. The locus of positive-dimensional fibers has codimension at least two. Indeed, it is closed by upper semicontinuity, and its inverse image is a proper closed subset of $Z$ of dimension at most $N-1$, with fibers of dimension at least one.

\paragraph{Simple branching.}
Use an affine chart on $X$ and solve each equation for its constant coefficient. The coordinates on $Z$ are then the point $x$ and the nonconstant coefficients. In these coordinates the Jacobian determinant of $\pi$ is, up to sign, the determinant of the square derivative matrix $J$ of the equations in $x$. Recenter each equation at $x$. Keeping its mixed coefficients fixed, this replaces its linear coefficients by the entries of its derivative by an invertible triangular change of coordinates. Thus each allowed entry of $J$ is an independent coordinate. The determinant is nonzero as a polynomial by the assignments in Lemma~\ref{unrestricted}. Its degree in each of these coordinates is at most one, so it has no repeated factor.

Consequently the critical divisor is reduced. Discard from the target a closed set of codimension at least two as follows. Discard the image closures of singular points of this divisor, of components with image dimension below $N-1$, and of the loci where a remaining component fails to map immersively to its image. The last loci have dimension at most $N-2$ by generic smoothness in characteristic zero, since the map to the image is generically finite. Discard also the singular locus of the reduced union of the image hypersurfaces. At any remaining critical point, the differential of $\pi$ has rank $N-1$ and is injective on the tangent space of the critical divisor.

Here is the local consequence. In analytic coordinates write $\pi(z,t)=(z,g(z,t))$, where $z$ has $N-1$ components. The critical divisor has reduced local equation $g_t=0$. The kernel direction $\partial_t$ is transverse to this smooth divisor, so $g_{tt}\ne0$. Solving $g_t=0$ for $t$, translating that solution to zero and factoring out the square of the translated variable gives the local form $(z,t)\mapsto(z,t^2)$ after analytic changes of coordinates. In particular the point is a double zero.

\paragraph{Separation at a critical point.}
We now show that the arrays with two distinct zeros, one critical, sharing a record coordinate lie in a subset of codimension at least two in $\mathcal L$. Use $a,b$ as in Lemma~\ref{unrestricted}, with $b\ge1$. In a finite fiber we must have $a<p$ and $b<n$. Otherwise a differing coordinate could vary along a projective line by linearity. If $a\ge1$, the deficit $qa+b-ab$ is at least two. Indeed for fixed $a\ge1$ its minimum over $1\le b\le n-1$ occurs at $b=n-1$, giving $m(p-a)+a-1$, which is at least two for $q=(p-1)m\ge3$. For $a=0$ and $b\ge2$ the deficit is already $b$.

For $a=0,b=1$ the two-zero incidence has deficit one. We show that criticality of the first zero imposes a further condition. Choose bases at each site sending the two coordinates to the first and second coordinate points. Do the same at every record where they differ, and put the shared record at the first coordinate point. At an edge with differing record points, vanishing at the second zero sets a mixed coefficient to zero and leaves all derivative slots at the first free. At the shared record it sets just the first site derivative slot at that edge to zero. The remaining slots still allow an invertible matrix. Use an assignment as in Lemma~\ref{unrestricted}, matching one edge per record to its record column, and the other $q$ edges at each site to its site columns. If the shared record uses a site column there, assign it the second site column. This gives a nonzero determinant specialization. Thus the critical pairs have image closure of dimension at most $N-2$ in this case as well.

\paragraph{Uniqueness of the critical zero.}
Over a smooth point of the image hypersurface, every critical point above it gives the same tangent hyperplane in coefficient space. For a critical zero $x$ its normal, up to a scalar, is the functional
\[
       \dot L\longmapsto\sum_{ir}c_{ir}\dot L_{ir}(X_i,Y_r),
       \qquad c^{\mathsf T}J=0,\quad c\ne0.
\]
This follows by differentiating the equations and eliminating the variation of $x$. The functional is nonzero since coefficients vary independently by edge. If there were two critical zeros, proportional normals would give proportional evaluation tensors at any edge with $c_{ir}\ne0$. The two zeros would agree in that record coordinate, excluded above.

\paragraph{Approach from the real side.}
There are real arrays with only simple zeros and at least one nonreal zero. To see this, select two points of $X$ conjugate to one another and different in every factor. The complex linear space of arrays vanishing at those points contains an array with only simple zeros. Indeed, independent complex projective coordinate changes send a pair from Lemma~\ref{unrestricted} to the selected pair. The linear space is defined over $\R$, so its real points are Zariski dense in it. This gives the desired real array. Simplicity and the presence of nonreal zeros persist on an open set.

Join a real array with $M$ simple real zeros to one in this latter open set by a generic real segment. We may avoid all the discarded sets, since the complex lines through a fixed point outside a set of dimension at most $N-2$ that meet that set sweep out dimension at most $N-1$. The exceptional sets can be taken closed and invariant under conjugation. The segment meets the critical values only finitely often and must meet them somewhere, since the number of real simple zeros is locally constant away from them.

At the first such value there is exactly one critical zero, real by conjugation. It is double. Properness and the local form above show that two real zeros approach it, while all other zeros have distinct simple real limits. None shares a record coordinate with the double zero. Choosing arbitrarily small real perturbations on the side with all zeros real enforces the generic properties of Lemma~\ref{unrestricted} while preserving these limits.
\end{proof}

\subsection{Prescribing three solutions}\label{pins}

Use $X_i=[F_i:t_i]$, $Y_r=[u_r:v_r]$, with $\lambda_r=u_r/v_r$. The homogeneous equations of our problem are
\begin{equation}\label{hom}
       v_r F_i A_{ir}-u_r(F_i-\mu t_i e)B_{ir}=0 .
\end{equation}
Consider the following three points of $X$, specified in every coordinate.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Point & Site $i$ & Record $r$\\
\midrule
$O$ & $[0:1]$ & $[0:1]$\\
$E$ & $[\mu e:1]$ & $[1:0]$\\
$T$ & $[D_i:1]$ & $[1:1]$\\
\bottomrule
\end{tabular}
\end{center}
The space of arrays in $\mathcal L$ vanishing at these points is exactly the family \eqref{hom} for data in $\V_D$. Indeed, vanishing at $O$ removes the $t_i v_r$ coefficient. Vanishing at $E$ fixes the $t_i u_r$ coefficient from the coefficients of $F_i u_r$. Vanishing at $T$ gives \eqref{compat}. The coefficients of $v_r F_i$ and $-u_r F_i$ recover $A_{ir},B_{ir}$ uniquely.

Use the arrays in Lemma~\ref{collision}. Select the two coalescing zeros in order, followed by any one of the remaining zeros. At each site the three coordinates have independent homogeneous representatives. The target triple at the site is also independent because $D_i,e$ are independent. At each record the three coordinates are distinct. We can therefore make independent real projective changes at every site and record carrying the triple to $O,E,T$. The transformed array has the form \eqref{hom}, with $M$ simple real zeros. Every zero other than $O,E$ has finite nonzero record ratios by Lemma~\ref{unrestricted}.

Fix a record and choose an affine chart containing the finitely many limiting coordinates. Write $a,b$ for the two coalescing coordinates before normalization and $c$ for the third. The map carrying $a,b,c$ to $0,\infty,1$ sends a remaining coordinate $y$ to
\[
                 \frac{y-a}{y-b}\,\frac{c-b}{c-a}.
\]
Both $y$ and $c$ stay separated from the common limit of $a,b$, so this expression tends to one. This also holds for $y=c$. Since there are only finitely many zeros and records, all admissible ratios are simultaneously positive and within $\eta$ of one sufficiently far along the sequence. The next change acts only at the sites and leaves these ratios fixed.

\begin{lemma}[Controlling the fitted rows]\label{contract}
For any prescribed neighborhoods of $D_i$ and any linear functionals $s_i$ on the row spaces with $s_i(e)=0$, $s_i(D_i)\ne0$, the transformed array can be chosen so that all zeros except $O,E$ have finite rows in those neighborhoods. At each site their $s_i$ values are pairwise distinct.
\end{lemma}

\begin{proof}
Work at one site. Write $o=(0,1)$, $z=(\mu e,1)$ and $d=(D_i,1)$. No other site point is on the projective line through $o,z$ by Lemma~\ref{unrestricted}. Choose a vector hyperplane $H$ containing $o,z$ and missing every other site point, including $[d]$. This avoids finitely many proper subspaces in the space of defining functionals. Every site point except $[o],[z]$ has a unique representative $d+h$ with $h\in H$.

Set $K=\{(F,t):s_i(F)=0\}$. Both $H$ and $K$ contain $o,z$ and are complementary to the line through $d$. Choose an isomorphism $L:H\to K$ preserving the two lines through $o$ and $z$ separately and making the last coordinates $t(Lh)$ pairwise distinct. To see that this is possible, use bases extending $o,z$ in each space. The first two basis vectors can be rescaled independently and arbitrary multiples of $o$ added to the remaining images. Since $t(o)=t(z)=1$, each equality on a nonzero difference of two $h$'s excludes a proper linear condition on these choices.

The linear map fixing $d$ and acting as $\varepsilon L$ on $H$ is invertible for $\varepsilon\ne0$ and fixes all three prescribed projective points. The image of $d+h$ has last coordinate $1+\varepsilon t(Lh)$. After affine normalization its row tends to $D_i$ as $\varepsilon\to0$ and has $s_i$ value
\[
                         \frac{s_i(D_i)}{1+\varepsilon t(Lh)}.
\]
For sufficiently small nonzero real $\varepsilon$ the required properties hold simultaneously. Apply the construction independently at every site.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
The preceding construction gives a compatible array with $M$ simple projective zeros and with all rows finite. Simplicity and avoidance of the row hyperplanes $t_i=0$ hold generically in $\V_D$ by closedness of projective projection. The count remains $M$ by the unrestricted count. To ensure that no additional zero has an inadmissible ratio, we justify the distinct-coordinate property inside the compatible family as well.

On the open set of arrays with only simple zeros, failure of pairwise coordinate distinctness is relatively Zariski closed. Indeed, in the incidence of ordered pairs of zeros the diagonal is closed and also open. In an affine chart write the local equations as $P(x)=0$. The difference $P(x)-P(y)$ equals $H(x,y)(x-y)$ for a polynomial matrix with $H(x,x)$ the Jacobian. Invertibility at a simple zero gives a Zariski neighborhood in which two zeros must coincide. Thus the off-diagonal incidence is closed over this open set. Requiring agreement in a chosen coordinate is closed there, and projection along $X\times X$ is closed. Our constructed array avoids this failure. The nonvanishing in Lemma~\ref{unrestricted}(3) also persists generically by closed projection and invariance under coordinate changes.

Only $O$ and $E$ have a zero or infinite ratio. Removing them leaves $M-2$ fits, with distinct rows and nonzero readings on every edge. The number $M$ is even, since exchanging two site labels acts freely on the assignments of nonempty blocks of records. Nonreal fits occur in conjugate pairs for real data, and $T$ is real. Hence at least one more fit is real. Finally, all simple real zeros persist under sufficiently small real perturbations inside $\V_D$. Finiteness, distinctness, the neighborhood conditions and the strict separations of Lemma~\ref{contract} persist as well. The strict bounds on the positive ratios persist by continuity, proving the last assertion.
\end{proof}
\clearpage
\section{Two shifted wave equations}\label{waves}

We now show that the finite data space above is attained in an inverse problem. Fix distinct sites $x_1,\ldots,x_p$ on a smooth manifold of dimension $d\ge2$ and a coordinate chart at each. Write $j^2_x u$ for the column consisting of the value, the $d$ first partial derivatives and the $d(d+1)/2$ second partial derivatives, counting each mixed derivative once. Thus
\[
           q=\binom{d+2}{2},\qquad e\,j^2_x u=u(x).
\]
For a scalar differential operator $D$ of order two, let $D_i$ be its row at $x_i$, so that $(Du)(x_i)=D_i j^2_{x_i}u$. Assume the principal quadratic form is nonzero at each site.

Each record $r$ comes from an unknown compactly supported smooth source $h_r$ common to its two settings. The two response operators $G_0,G_\mu$ are two-sided inverses on compact tests for $D$ and $D-\mu$, respectively. That is, for $P=D$ or $D-\mu$, its operator $G$ satisfies $PGh=h$ and $GPz=z$ for all compactly supported smooth $h,z$. We observe
\[
               A_{ir}=j^2_{x_i}G_0h_r,\qquad
               B_{ir}=j^2_{x_i}G_\mu h_r
\]
up to the two list scales described in Section~1. The shift $\mu$ is known and constant. In a comparison of two models, the alternative source may differ from the true source but must again be shared across its two settings.

\begin{proposition}[Realization of compatible data]\label{realize}
If arbitrary compactly supported smooth sources are allowed, the pairs attainable in physical normalization are exactly $\V_D$.
\end{proposition}

\begin{proof}
Necessity follows by evaluating both equations at each site. For sufficiency, work with a single record. Seek a compactly supported smooth $z$ such that at all observed sites
\[
              j^2 z=(B-A)/\mu,\qquad j^2(Dz)=B.
\]
The value of $Dz$ is already correct by \eqref{compat}. Choose the third derivatives of $z$ to prescribe the first derivatives of $Dz$, then its fourth derivatives to prescribe the second derivatives of $Dz$. At each step, after lower derivatives are fixed, the linear map on the highest symmetric tensor is contraction with the principal form. Its dual is multiplication of a homogeneous polynomial by the nonzero principal polynomial, which is injective. Thus both maps are onto. Taylor polynomials with cutoffs equal to one near the sites and supported in disjoint coordinate patches realize all the chosen derivatives.

Put $h=D(D-\mu)z$. Since the shift is constant, the operators commute. The two responses are $(D-\mu)z$ and $Dz$, giving the required columns. Repeat independently for every record.
\end{proof}

\subsection{What is determined about a metric?}

Consider
\begin{equation}\label{wave}
        D=\rho(\Box_g-V)\rho^{-1},
\end{equation}
where $g$ is a smooth globally hyperbolic Lorentzian metric, $\rho>0$ a smooth function, and $V$ a smooth real potential. Take the retarded inverses of the two settings, which exist for these wave operators \cite[Example 3.3]{bar}. The principal coefficients give $g^{-1}(x_i)$ directly, with a factor of two for off-diagonal entries in the row convention above. The unknown $\rho$ is common to both settings, separate from the constant list scales.

\begin{corollary}\label{metric}
With the source freedom of Proposition~\ref{realize}, the threshold $n_*$ in Theorem~\ref{main} suffices for generic recovery of the metric at the sampled sites from complete observations. It is sharp in the class \eqref{wave}, even for positive gain ratios. At equality, on a nonempty real open set, all $M-2$ fits give distinct Lorentzian metric values at every site with positive gain ratios as close to one as prescribed.
\end{corollary}

\begin{proof}
For sufficiency, recover the rows by Theorem~\ref{main}. For sharpness it suffices to work on $\R^d$ near the standard Minkowski metric, with $\rho=1$, $V=0$ initially. Small prescribed changes of the principal rows are realized by adding constant symmetric tensor perturbations to the inverse metric with disjoint smooth cutoffs. For small perturbations the metric remains Lorentzian, $t$ is temporal and causal coordinate speeds are uniformly bounded. Every inextendible causal curve then meets each constant-$t$ slice. Indeed, a finite endpoint in $t$ would give a spatial limit by the speed bound, allowing extension. The slices are Cauchy.

Once $g$ is chosen, conjugation adds $-2g^{ab}\partial_a\log\rho$ to the first-order coefficient in direction $b$. Since the metric is invertible, prescribing the gradient of $\log\rho$ at each site gives all desired first-order changes. The potential supplies the remaining scalar coefficient. Disjoint cutoffs again realize these prescriptions. Thus every row tuple in a neighborhood of the initial one is available in \eqref{wave}.

Below equality, vary a principal entry by Theorem~\ref{main}. At equality use the positive-ratio construction of Theorem~\ref{main} and apply Lemma~\ref{contract} with $s_i$ the coefficient of $\partial_t^2$. In each case an alternative fit has physical columns $(A_{ir},\lambda_r B_{ir})$. Proposition~\ref{realize} gives a source for each such pair of lists in the alternative model. The observations agree up to the allowed scales.
\end{proof}

\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Sites $p$ in dimension four & 2 & 3 & 4 & 6 & 16 & 17\\
Generic threshold $n_*$ & 31 & 23 & 21 & 19 & 17 & 16\\
\bottomrule
\end{tabular}
\end{center}

At $d=4$, $p=2$, $n=30$ the count is $\binom{30}{15}-2=155{,}117{,}518$. All these fits can occur together with positive ratios on the open sets just constructed. This is an existence statement, and other real data may have far fewer real fits. Each paired record includes the values and derivatives through order two at both settings at every observed site. The result gives neither recovery between sites nor a numerical stability guarantee.

\clearpage
\subsection{When sources vanish at the sites}\label{free}

The assumption on sources changes the threshold substantially. In the preceding model generic data have $h_{ir}\ne0$, and competing models may vary the common source of each record. Suppose instead that the sources are \emph{known} to vanish at all observed sites in every admissible model. The observations then impose two linear conditions per site and record, regardless of the relative gain.

\begin{proposition}[Source-free sites]\label{zeros}
At a site $i$ with $k$ incident records, take the data generic in
\[
             \prod_{r:\,ir\in\E}\big(\ker D_i\times\ker(D_i-\mu e)\big).
\]
The affine space of coefficient rows compatible with the source-free condition has dimension $\max(q-2k,0)$. Thus $\lceil q/2\rceil$ records at one site suffice and are generically necessary to recover its row. The gain ratios remain undetermined. For \eqref{wave} the same result holds if the sources must vanish on some neighborhood of each site, with no other support restriction.
\end{proposition}

\begin{proof}
For each record the candidate row satisfies
\[
              F_i A_{ir}=0,\qquad F_i B_{ir}=\mu e B_{ir}.
\]
Changing either list scale leaves these equations invariant. Subtract the equations for $D_i$. The difference row annihilates the span of the $2k$ columns. Their two allowed hyperplanes are distinct, with a common subspace of dimension $q-2$. For $k\ge1$, take one column from each hyperplane outside their intersection. These give two independent directions modulo the intersection. Use the remaining columns to span up to $\min(2k-2,q-2)$ independent directions in the intersection. This realizes the maximum rank $\min(2k,q)$, so it holds generically by nonvanishing of a minor. The case $k=0$ is immediate.

For sources vanishing at the points themselves, Proposition~\ref{realize} already realizes these data, since the source values are forced to be zero. To require vanishing on neighborhoods, first realize the two prescribed jets separately by local solutions $u,v$ of $Du=0$ and $(D-\mu)v=0$. In coordinates adapted to a spacelike Cauchy surface through the site, prescribe the tangential derivatives through order two of each initial value and through order one of its normal derivative. The equation fixes the remaining second normal derivative. Smooth compactly supported Cauchy data with these Taylor coefficients exist, and the wave Cauchy theorem gives the solutions \cite[Theorem 3.2.11]{bgp}.

On disjoint patches put $z=(v-u)/\mu$ near each site and extend by smooth cutoffs to a compactly supported function. There $Dz=v$ and $(D-\mu)z=u$. Hence $h=D(D-\mu)z$ vanishes near the sites and the two inverses give the prescribed jets. This construction applies separately to each record and to each allowed wave model.
\end{proof}

In four dimensions the row has 15 entries. Eight generic records at a single source-free site suffice. With unknown source values, even arbitrarily many records at just one site leave the ratios free to absorb small changes of the row whenever both readings are nonzero. The two-site threshold of 31 belongs to this latter model. Neither threshold counts raw scalar measurements or covers an arbitrary restriction on where sources may be placed.
\clearpage
\section{Exact checks in finite examples}\label{checks}

\subsection{All eighteen fits with positive gain ratios}
We give two data sets for the smallest two-site equality case in our range. In both take $\mu=1$, $e=(1,0,0)$, $D_1=D_2=(0,1,0)$. The following columns, written horizontally, give an example in which all eighteen admissible fits have positive ratios.
\begin{center}\small
\begin{tabular}{@{}ccccc@{}}
\toprule
$r$ & $A_{1r}^{\mathsf T}$ & $B_{1r}^{\mathsf T}$ & $A_{2r}^{\mathsf T}$ & $B_{2r}^{\mathsf T}$\\
\midrule
1 & $(0,-149,-85)$ & $(1,-148,-85)$ & $(74,-52,69)$ & $(-56,-108,137)$\\
2 & $(0,-1,-147)$ & $(0,-1,-139)$ & $(-14,-143,-80)$ & $(14,-129,-79)$\\
3 & $(-46,6,-135)$ & $(11,17,-16)$ & $(-135,-93,-42)$ & $(84,-9,-35)$\\
4 & $(-26,-62,-30)$ & $(96,34,-63)$ & $(-139,1,64)$ & $(29,30,23)$\\
5 & $(-10,72,-65)$ & $(21,93,-65)$ & $(1,58,148)$ & $(-1,57,148)$\\
6 & $(10,141,-23)$ & $(-19,122,-25)$ & $(0,2,109)$ & $(0,2,127)$\\
\bottomrule
\end{tabular}
\end{center}
\noindent With fitted rows $x,y$, eliminate each ratio to get
\[
  (x A_{1r})((y-e)B_{2r})-(y A_{2r})((x-e)B_{1r})=0 .
\]
Use zero-based coordinates and $w=y_0+2y_1+y_2$ in place of $y_2$. A lexicographic Gr\"obner basis over $\mathbb Q$ expresses the other five coordinates as polynomials in $w$ and yields a square-free polynomial of degree 20 in $w$. All twenty roots are real. The two discarded points $O,E$ have $w=0,1$, and the true fit has $w=2$.

Write $P$ for the degree-18 polynomial left after dividing out $w(w-1)$. Substitute the five polynomial expressions into the numerators $xA_{1r},yA_{2r}$ and denominators $(x-e)B_{1r},(y-e)B_{2r}$. Reduce each expression modulo $P$ to preserve its values at the remaining roots. The script isolates the roots of $P$ in rational intervals of width at most $10^{-30}$, then evaluates the remainders by Horner's rule with rational interval arithmetic. On every interval each numerator and corresponding denominator have the same strict sign. The determinant equations make the two ratios agree. This certifies all $18\cdot6=108$ positive ratios, with both sites checked separately.

\paragraph{An example with six real fits.}
The same elimination for the following data again yields twenty simple roots but only eight real ones, including $O,E$. After removing those two points, all numerators and denominators are coprime to the remaining polynomial. Only six of the eighteen admissible fits are real.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
$r$ & $A_{1r}^{\mathsf T}$ & $B_{1r}^{\mathsf T}$ & $A_{2r}^{\mathsf T}$ & $B_{2r}^{\mathsf T}$\\
\midrule
1 & $(-3,4,-2)$ & $(-7,-3,-4)$ & $(5,4,-3)$ & $(0,4,2)$\\
2 & $(4,4,-4)$ & $(0,4,-5)$ & $(1,3,1)$ & $(-6,-3,2)$\\
3 & $(1,1,2)$ & $(4,5,5)$ & $(-2,3,-2)$ & $(2,5,4)$\\
4 & $(-3,-1,3)$ & $(2,1,0)$ & $(-3,-3,5)$ & $(3,0,2)$\\
5 & $(0,1,-2)$ & $(-6,-5,4)$ & $(1,1,-3)$ & $(-6,-5,2)$\\
6 & $(-1,-1,-1)$ & $(-3,-4,-4)$ & $(0,1,-5)$ & $(-6,-5,-5)$\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\subsection{Graph and wave checks}
\paragraph{Observation graphs.}
For three labeled sites and $q=3$ we enumerated every multiset of one to eight nonempty record neighborhoods. The subset conditions in Theorem~\ref{sparse} and the matching procedure in Section~2.4 agreed on all $\binom{15}{7}-1=6{,}434$ designs. Of these, $5{,}834$ failed the local test, $259$ passed only the local test, and $341$ passed both. This comparison checks two ways of evaluating the criterion. It does not solve the polynomial equations on every graph.

\paragraph{Two positive fits in dimension four.}
For $(p,n)=(2,30)$ and $(16,16)$, the script constructs integer pairs with two different inverse metrics, $\operatorname{diag}(-1,1,1,1)$ and $\operatorname{diag}(-1,2,1,1)$, and constant gain ratios one and two. It checks both systems exactly and obtains Jacobian ranks 60 and 256, respectively, at both solutions modulo the prime 65521. A nonzero full-size minor modulo this prime certifies nonsingularity over the rationals. These examples supplement the proofs, which do not depend on computation.

\subsection{Finding and verifying the integer examples}
We found the positive example in Section~5.1 through a numerical search. Starting from the factored equations of Section~3.1, we used linear programming to choose perturbations and Newton iteration to follow the twenty real zeros. We looked for a pair of zeros whose coordinates were adjacent at every record in the cyclic order on $\mathbb P^1(\mathbb R)$. Sending that pair to zero and infinity places all the remaining ratios in the same interval of the complement. Sending a third zero to one makes the occupied interval positive. We normalized the site coordinates as in Section~\ref{pins}, rescaled the equations, and rounded to integers while imposing the compatibility relation exactly.

Run \texttt{python anc/search.py} from the extracted source directory to replay the search with a fixed seed. Numerical choices can vary across installations. The exact certificate starts from the printed integers and runs independently with \texttt{python anc/checks.py}. It processes the second table first. The file \texttt{anc/checks.log} gives the expected output. Only the six-record examples are solved exhaustively. The larger count in Section~4.1 follows from Theorem~\ref{main}.

\section*{Methodology}
Ryan Werner Bastek initiated and directed the investigation. OpenAI's ChatGPT and Codex formulated the model, developed the proofs, searched the literature, drafted the article, and wrote and ran the code. Bastek supplied two reviews by Anthropic's Claude Opus 5.6. The first reported a six-record example with 15 of 18 fits having positive gain ratios. It prompted the general positivity argument and the analysis of source-free sites. OpenAI's tools found a different example with all 18 fits positive and verified it by exact arithmetic. The second review covered Sections~3.2--3.3 and~4.2 and checked the positive example. The numerical search used Python, NumPy and SciPy. The exact checks used Python, SymPy and NumPy. Both reviews were by AI. No independent human review or formal proof verification is claimed.

\clearpage
\begingroup

\small
\begin{thebibliography}{18}
\setlength{\itemsep}{3pt plus 1pt minus 1pt}
\bibitem{bal}
G. Bal and G. Uhlmann.
\doi{10.1002/cpa.21453}{Reconstruction of coefficients in scalar second-order elliptic equations from knowledge of their solutions}.
\emph{Comm. Pure Appl. Math.} \textbf{66} (2013), 1629--1652.
\bibitem{bar}
C. B\"ar.
\doi{10.1007/s00220-014-2097-7}{Green-hyperbolic operators on globally hyperbolic spacetimes}.
\emph{Comm. Math. Phys.} \textbf{333} (2015), 1585--1615.
\bibitem{bgp}
C. B\"ar, N. Ginoux and F. Pf\"affle.
\href{https://ems.press/books/esi/34}{\emph{Wave Equations on Lorentzian Manifolds and Quantization}}.
ESI Lectures in Mathematics and Physics, European Mathematical Society, 2007.
\href{https://arxiv.org/abs/0806.1036}{arXiv:0806.1036}.
\bibitem{bnt}
M. Bertolini, R. Notari and C. Turrini.
\doi{10.1007/s00009-025-02819-0}{Birational geometry of critical loci in algebraic vision}.
\emph{Mediterr. J. Math.} \textbf{22} (2025), article 56.
\href{https://arxiv.org/abs/2408.02067}{arXiv:2408.02067}.
\bibitem{breiding}
P. Breiding, F. Gesmundo, M. Micha{\l}ek and N. Vannieuwenhoven.
\doi{10.1016/j.acha.2023.03.006}{Algebraic compressed sensing}.
\emph{Appl. Comput. Harmon. Anal.} \textbf{65} (2023), 374--406.
\bibitem{dm}
A. L. Dulmage and N. S. Mendelsohn.
\doi{10.4153/CJM-1958-052-0}{Coverings of bipartite graphs}.
\emph{Canad. J. Math.} \textbf{10} (1958), 517--534.
\bibitem{esterov}
A. Esterov.
\doi{10.1112/S0010437X18007868}{Galois theory for general systems of polynomial equations}.
\emph{Compos. Math.} \textbf{155} (2019), 229--245.
\href{https://arxiv.org/abs/1801.08260}{arXiv:1801.08260}.
\bibitem{gbs}
\'O. Gonz\'alez, C. Beltr\'an and I. Santamar\'ia.
\doi{10.1109/TIT.2015.2482493}{On the number of interference alignment solutions for the $K$-user MIMO channel with constant coefficients}.
\emph{IEEE Trans. Inform. Theory} \textbf{61} (2015), 6028--6048.
\href{https://arxiv.org/abs/1301.6196}{arXiv:1301.6196}.
\bibitem{hall}
P. Hall.
\doi{10.1112/jlms/s1-10.37.26}{On representatives of subsets}.
\emph{J. London Math. Soc.} \textbf{10} (1935), 26--30.
\bibitem{jer}
G. Jeronimo and J. Sabia.
\doi{10.1016/j.jsc.2006.03.006}{Computing multihomogeneous resultants using straight-line programs}.
\emph{J. Symbolic Comput.} \textbf{42} (2007), 218--235.
\bibitem{lls}
M. Lassas, T. Liimatainen and M. Salo.
\doi{10.1007/s00208-019-01818-3}{The Poisson embedding approach to the Calder\'on problem}.
\emph{Math. Ann.} \textbf{377} (2020), 19--67.
\href{https://arxiv.org/abs/1806.04954}{arXiv:1806.04954}.
\bibitem{li}
Y. Li, K. Lee and Y. Bresler.
\doi{10.1109/TSP.2016.2598311}{Optimal sample complexity for blind gain and phase calibration}.
\emph{IEEE Trans. Signal Process.} \textbf{64} (2016), 5549--5556.
\href{https://arxiv.org/abs/1512.07293}{arXiv:1512.07293}.
\bibitem{mm}
R. D. McKelvey and A. McLennan.
\doi{10.1006/jeth.1996.2214}{The maximal number of regular totally mixed Nash equilibria}.
\emph{J. Econom. Theory} \textbf{72} (1997), 411--425.
\bibitem{mcl}
A. McLennan.
\href{https://ftp.gwdg.de/pub/misc/EMIS/journals/BAG/vol.40/no.2/6.html}{The maximum number of real roots of a multihomogeneous system of polynomial equations}.
\emph{Beitr\"age Algebra Geom.} \textbf{40} (1999), 343--350.
\bibitem{pbn}
D. L. Pimentel-Alarc\'on, N. Boston and R. D. Nowak.
\doi{10.1109/JSTSP.2016.2537145}{A characterization of deterministic sampling patterns for low-rank matrix completion}.
\emph{IEEE J. Sel. Topics Signal Process.} \textbf{10} (2016), 623--636.
\doi{10.1109/JSTSP.2016.2618502}{Corrections}, ibid., 1567.
\href{https://arxiv.org/abs/1503.02596v3}{arXiv:1503.02596v3}.
\bibitem{tao}
L. Tao.
\href{https://hexagonmath.org/2612.04637v1}{Local conformal-scale identification and a sharp noisy measurement rate from a single massive scalar response}.
\emph{Hexagon}, 2612.04637v1 (2026).
\bibitem{wang}
N. Wang, J. M. Hendrickx and D. V. Dimarogonas.
From local to global identifiability of dynamic networks: computing and reducing the identifiability degree.
Preprint (2026), \href{https://arxiv.org/abs/2612.16938v1}{arXiv:2612.16938v1}.
\bibitem{whiteley}
W. Whiteley.
\doi{10.1007/BF02187716}{A matroid on hypergraphs, with applications in scene analysis and geometry}.
\emph{Discrete Comput. Geom.} \textbf{4} (1989), 75--95.
\end{thebibliography}
\endgroup
\end{document}